\documentclass[11pt,letterpaper,abstract=true]{scrartcl}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[UKenglish]{babel}
\usepackage{csquotes}
\usepackage{mathtools}
\usepackage{amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{tabularx}
\usepackage{etoolbox}
\usepackage{enumitem}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\hypersetup{
    colorlinks=true,
    linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black,
    pdftitle={A (3/2 + epsilon)-Approximation for Rigid Parallel Jobs with Polynomial Dependence on 1/epsilon},
    pdfauthor={Klaus Jansen and Felix Ohnesorge},
    pdfsubject={Nonpreemptive scheduling on identical processors},
    pdfkeywords={rigid parallel jobs, makespan minimisation, approximation algorithms}
}
\numberwithin{equation}{section}

\setlist[enumerate]{itemsep=2pt,topsep=5pt}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\area}{\mathcal A}
\newcommand{\dem}{\operatorname{dem}}
\newcommand{\ee}{\varepsilon}
\newcommand{\doi}[1]{\mbox{\textsc{doi}\enspace\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\definecolor{deep}{RGB}{32,87,123}
\definecolor{lightfill}{RGB}{202,226,238}
\definecolor{halfcolor}{RGB}{175,103,47}
\definecolor{halffill}{RGB}{244,224,196}

\title{\LARGE A $(3/2+\ee)$-Approximation for Rigid Parallel Jobs\\
    with Polynomial Dependence on $1/\ee$}
\author{%
    Klaus Jansen\thanks{Kiel University, \href{mailto:kj@informatik.uni-kiel.de}{kj@informatik.uni-kiel.de},
    \url{https://orcid.org/0000-0001-8358-6796}}
    \and
    Felix Ohnesorge\thanks{Kiel University, \href{mailto:foh@informatik.uni-kiel.de}{foh@informatik.uni-kiel.de},
    \url{https://orcid.org/0009-0003-8023-3380}}
}
\date{}
\AfterEndEnvironment{abstract}{%
    \par\smallskip
    {\small\noindent\textbf{Keywords.} Rigid parallel jobs, makespan minimisation, approximation algorithms.\par
    \smallskip\noindent\textbf{Classification.} Theory of computation, approximation algorithms and scheduling algorithms.\par}%
}

\begin{document}
\maketitle
\begin{abstract}
  A rigid job requires a prescribed number of processors throughout its execution.
  We give a deterministic $(3/2+\ee)$-approximation for scheduling $n$ such jobs
  on any number of identical processors. For $k=\lceil1/\ee\rceil$, the algorithm
  uses $O(n(\log(2k)+\log\log(4n)))+k^{O(1)}$ arithmetic operations.
  If input records include the bit lengths of their integer fields, the bound
  improves to $O(n\log(2k))+k^{O(1)}$. On binary input of length $N$, we obtain
  a bit complexity of $k^{O(1)}N\log^{O(1)}(2N)$, including a compact assignment
  of fixed processor sets. The key is to reserve enough capacity to absorb a
  constant amount of work lost in grouping. This lets us divide the schedule
  into a bounded number of blocks independently of $\ee$. In each block a
  single time counter records the progress of jobs requiring more than half
  the processors. Sampling their demand at equally spaced times suffices to
  decide which other jobs can run alongside them.
\end{abstract}

\section{Introduction}

How much time do we need to run a collection of parallel jobs if each job
specifies exactly how many processors it needs? Even for jobs of unit duration,
the answer can depend on whether the processor demands admit a perfect
partition. With arbitrary durations, the capacity that becomes available
when a job finishes may suffice for some waiting jobs and exclude others. We study how the running time
of an approximation algorithm depends on the distance of its guarantee from
the hardness threshold of~$3/2$.

In the problem $P\mid\mathrm{size}_j\mid C_{\max}$, all $n$ jobs are available
at time zero on $m$ identical processors. Job $j$ has a positive rational
processing time $p_j$ and an integer demand $d_j\in\{1,\ldots,m\}$. A schedule
chooses a start $s_j\ge0$ and a fixed set of $d_j$ processors for the interval
$[s_j,s_j+p_j)$. The labels of these processors need not be consecutive.
Simultaneous jobs must use disjoint sets. We minimise the makespan
$C_{\max}=\max_j(s_j+p_j)$ and denote the optimum by $\OPT$. We assume $n\ge1$
and write $p_{\max}=\max_jp_j$. The empty instance has the empty schedule.

\subsection{Approximation guarantee and running time}

Each job is listed individually. The input gives $m$ once and encodes the
demands and the numerators and denominators of the processing times in binary.
Let $L$ be the length of this instance and let
$N=L+\langle\ee\rangle+2$, where $\langle\ee\rangle$ is the bit length
of the positive rational accuracy in the bit model. Logarithms in running
times are to base two.

\begin{theorem}[Main result]\label{thm:main}
For every $\ee>0$, set $k=\lceil1/\ee\rceil$. There is a deterministic algorithm for
$P\mid\mathrm{size}_j\mid C_{\max}$ that returns a schedule of makespan at most
$(3/2+\ee)\OPT$, including a compact assignment of fixed processor sets. For $d=2^{1597}$
the algorithm has the following running times, with rational $\ee$ in the bit model.
\[
\begin{array}{ll}
O\bigl(n(\log(2k)+\log\log(4n))+k^d\bigr) & \text{elementary arithmetic operations},\\
O\bigl(k^d N\log^{O(1)}(2N)\bigr) & \text{bit operations}.
\end{array}
\]
If input records also give the binary lengths of their integer fields, the arithmetic
bound improves to $O(n\log(2k)+k^d)$.
\end{theorem}

For fixed accuracy the arithmetic cost is $O(n\log\log(4n))$, or linear
with the length information. The degree in \cref{thm:main} is a sufficient
upper bound. Its size makes the algorithm primarily of theoretical interest.
The bit bound also gives a trade-off in which the cost of the input and the
cost of accuracy appear as separate terms.

\begin{corollary}\label{cor:additive}
For any fixed $\nu>0$, the same guarantee can be obtained in
$O_\nu(N^{1+\nu})+k^{O_\nu(1)}$ bit operations.
\end{corollary}
\begin{proof}
Bound the logarithmic factor in \cref{thm:main} by $O_\nu(N^{\nu/2})$.
If $k^d\le N^{\nu/2}$ the product is $O_\nu(N^{1+\nu})$.
Otherwise $N<k^{2d/\nu}$ and the product is $O_\nu(k^{2d(1+1/\nu)})$.
\end{proof}

\subsection{Related work}\label{sec:related}

\paragraph{The threshold at $3/2$.}
For unit processing times the problem is bin packing with item sizes
$d_j/m$~\cite{bdw}. Indeed, rounding all starts down to integers preserves
the order and disjointness of jobs on each processor. The jobs starting
in any one slot form a bin, and conversely each bin fits in one slot.
This special case admits a linear-time absolute $3/2$-approximation
by Berghammer and Reuter~\cite{br}.
It also gives the lower bound for arbitrary durations~\cite{droz,johannes,spaa}.
Take an instance of \textsc{Partition} with positive integers of sum $2m$,
each at most $m$, and use them as the demands of unit jobs. A partition
gives a schedule of length two. Conversely, a schedule of length less than
three uses only slots zero and one after rounding. Both must be full, giving
a partition. Thus a polynomial-time absolute ratio below $3/2$ would imply
$\mathrm{P}=\mathrm{NP}$. The same conclusion holds for any guarantee
$\alpha\OPT+b(n)$ with fixed $\alpha<3/2$ and polynomial $b$~\cite{johannes}.
Indeed, multiplying all durations by a positive integer $D>b(n)/(3-2\alpha)$
separates the upper bound $2\alpha D+b(n)$ on a yes-instance from the
lower bound $3D$ on a no-instance.

\paragraph{The role of the processor count.}
For integral durations, Du and Leung~\cite{du} gave pseudo-polynomial
algorithms for two and three processors and proved strong NP-hardness
for five or more. Henning, Jansen, Rau and Schmarje~\cite{hjrs} settled
the remaining case by proving strong NP-hardness for four processors.
For fixed $m$, Amoura et al.~\cite{amoura} and Jansen and Porkolab~\cite{jp}
gave polynomial-time approximation schemes. The latter runs in linear
time for fixed $m$ and $\ee$. The more general schemes of Chen and
Miranda~\cite{cm} and Jansen and Porkolab~\cite{general} also apply
here. For each job $j$ one can list every subset of $d_j$ processors
as an alternative. Jansen and Th\"ole~\cite{jt} obtained a scheme for
rigid jobs whenever $m$ is polynomially bounded in $n$. With binary
demands, even a unit-time instance can have $m$ exponential in $n$.

\paragraph{List scheduling and preemption.}
Taking the processors as a single renewable resource gives the factor-two
list-scheduling bound of Garey and Graham~\cite{gg}, as observed by
Turek, Wolf and Yu~\cite{twy} and Ludwig and Tiwari~\cite{lt}.
Feldmann, Sgall and Teng~\cite{fst} sharpened the bound to $2-1/m$
against the optimal \emph{preemptive} makespan~\cite{johannes,spaa}.
With release dates, Naroska and Schwiegelshohn~\cite{ns} proved a factor
of $2-1/m$ against the nonpreemptive optimum, and Johannes~\cite{johannes}
proved a factor of two against the preemptive optimum.
For independent jobs available at time zero, Jansen and
Porkolab~\cite{preempt} computed the preemptive optimum
by linear programming in time linear in $n$ and polynomial in $m$.

\paragraph{Absolute guarantees for unrestricted $m$.}
For integral durations, Jansen~\cite[Theorem~1.1]{spaa} states a
$(3/2+\ee)$ guarantee with
$O(n\log n)+f(1/\ee)$ arithmetic operations, leaving $f$ unspecified.
Theorem~1.2 of the same paper gives the ratio for jobs with a list of
admissible processor counts and corresponding durations. A singleton
list gives a rigid job. Clearing denominators preserves the ratio for
rational durations.

Jansen and Rau~\cite{resource} studied scheduling with a single resource
constraint. Each job occupies one machine and a prescribed amount of a
renewable resource. With $n$ machines and resource capacity $m$ the
machine constraint is redundant, and a job of resource demand $d_j$
models a rigid job. Their $(3/2+\ee)$-approximation then applies, with
a polynomial degree depending on $\ee$.

The contribution of \cref{thm:main} is the running time at this ratio.
The dependence on $1/\ee$ is polynomial, and the bit bound is nearly
linear in the binary input length for fixed accuracy.
Appendix~\ref{app:spaa} examines the duration cutoff in the enumeration
of~\cite{spaa}. Our running-time proof is independent of that enumeration.

\paragraph{Bounds with an additive term.}
The scaling argument above leaves room for a leading coefficient below
$3/2$ when the additive term is $p_{\max}$, since this term scales with
the processing times.
Li~\cite{li} analysed the asymptotic performance of scheduling demand
classes separately. Jansen and Rau~\cite{cluster} obtained
$(1+\ee)\OPT+p_{\max}$ in linear time for fixed $\ee$. They also proved
this guarantee for the more general resource constraint problem
in polynomial time for fixed $\ee$~\cite[Theorem~2]{resource}.

For rigid jobs, the simpler algorithm of Jansen and Rau~\cite{cluster}
achieves $(3/2)\OPT+p_{\max}$. Edler, Jansen, Ohnesorge and
Pirotton~\cite{edler} improved this bound to $(4/3)\OPT+p_{\max}$
in $O(n\log(2n))$ time. Both papers use these bounds to distribute jobs
among several clusters, with each job confined to one cluster.
For a single cluster the bound of~\cite{edler} already implies
$(3/2+\ee)\OPT$ when $p_{\max}\le(1/6+\ee)\OPT$. In general,
$p_{\max}$ can equal $\OPT$, so controlling the placement of the longest
jobs is essential for an absolute guarantee.

\paragraph{Contiguity and the choice of objective.}
Requiring consecutive processor labels gives strip packing without
rotations, with rectangles of width $d_j$ and height $p_j$.
B\l{}\k{a}dek et al.~\cite{contig} showed that this restriction can
increase the optimum already for $m=4$, but never for $m\le3$.
For strip packing, Harren et al.~\cite{harren} obtained $5/3+\ee$ in
polynomial time. With polynomially bounded strip width, Jansen and
Th\"ole~\cite{jt} obtained $3/2+\ee$. Jansen and Rau~\cite{strip}
achieved $5/4+\ee$ in time pseudo-polynomial in the width, matching
the lower bound of~\cite{hjrs} up to $\ee$.

Demand strip packing fixes the time horizon and minimises the peak
demand. G\'alvez et al.~\cite{galvez} and Deppert et al.~\cite{deppert}
obtained $5/3+\ee$. Jansen, Rau and Tutas~\cite{jrt}
gave a pseudo-polynomial $(5/4+\ee)$-approximation and studied rigid
scheduling with extra processors. Eberle et al.~\cite{ehrw} obtained
a polynomial-time $(3/2+\ee)$-approximation for demand strip packing.
The two objectives have the same feasibility test at a given horizon
and capacity. Approximating the peak, however, can exceed the prescribed
capacity even when the horizon is feasible.

\paragraph{Moldable jobs.}
For a moldable job the algorithm chooses the processor count before
execution. Jansen's asymptotic scheme~\cite{afptas} has an additive
term and runs in time polynomial in $n$, $m$ and $1/\ee$.
In the monotone model each count from one to $m$ is available. As the
count increases, processing time is nonincreasing and work (processing
time times processor count) is nondecreasing.
Mouni\'e, Rapine and Trystram~\cite{mrt} used a knapsack problem to
assign jobs to two shelves and obtained $3/2+\ee$. Jansen and Land~\cite{land}
achieved this ratio in time linear in $n$ and polynomial in $k$ and
$\log(2m)$. Grage, Jansen and Ohnesorge~\cite{gjo} accelerated the
knapsack step using compression and convolution. Wu, Zhang and Chen~\cite{wzc}
achieved $3/2$, and Jansen and Ohnesorge~\cite{jo} obtained
$1.4593+\ee$ even with consecutive processors. These algorithms exploit
the freedom to change a job's demand when constructing the schedule.
For rigid jobs the demands are known before we decide which jobs run together.

\paragraph{Techniques used here.}
Both Jansen~\cite{spaa} and Jansen and Rau~\cite{resource} stretch a
schedule to create space for jobs left over by a fractional assignment.
We use two reserves whose widths and lengths are bounded below by
positive constants independent of $\ee$. This lets us absorb a constant
loss from grouping.
As in~\cite{spaa}, we combine duration rounding and elimination
from Jansen and Solis-Oba~\cite{solis} with the delay of long jobs
from Jansen and Th\"ole~\cite{jt}. We group jobs in sorted order
as in the bin packing scheme of Fernandez de la Vega and Lueker~\cite{fdl}
and use the fractional configurations of Kenyon and R\'emila~\cite{kr}
to pack short jobs in layers. We fill residual space by shelf
packing~\cite{nfdh} and search for the makespan by dual
approximation~\cite{hs}.

\subsection{How to keep the number of time counters constant}

Consider a proposed makespan $T$ and measure time in units of $T$.
Call $d_j/m$ the \emph{width} of job $j$. Two jobs wider than one half
cannot overlap. We call them \emph{serial}. Every job lasting
more than half a feasible horizon crosses its midpoint. These long jobs
may have very small widths, so there may be many of them. We arrange for
the longest jobs to finish at one of at most four times.

The extra half horizon lets us reserve a narrow strip for at least half
a time unit and half the processor capacity for almost one sixth of a time unit.
The first reserve takes narrow jobs, including long ones. The second takes
short jobs that can use up to half the processors. These reserves absorb
a fixed amount of work lost when grouping jobs. We can therefore choose
the duration cutoff for individual placement from an absolute number of
levels. A weighted averaging argument simultaneously bounds the work we
set aside and the number of job endpoints at which we must cut the schedule.

The starts of the longest jobs can still create many changes in load.
Between consecutive completion times their load only increases. We divide
the remaining capacity profile into pieces of small variation. On each
piece a cyclic rearrangement moves most of the work to times with at least
as much capacity. It leaves a constant number of blocks in which we can run
the serial jobs in decreasing order of width. Sampling this order at a fixed
number of points per block determines which combinations of other jobs fit.
A shift by one sample interval suffices to realise the combinations.
Only the elapsed time in each block needs a counter whose range grows with
$k$. A bound of $O(k)$ such counters would already allow $k^{O(k)}$ states.

\paragraph{Cost models.}
An elementary operation is an exact rational addition, subtraction,
multiplication, division, comparison or indexed record access. We use binary
search for rounding in bounded ranges. For list indices, a table of
$\lfloor i/2\rfloor$ built by writing each value twice gives constant-time
midpoints. The bit bound charges for operands, addresses and the output.
Listing every assigned processor separately can require $\sum_jd_j$ entries.

Section~\ref{sec:bands} describes one trial.
Sections~\ref{sec:gap}--\ref{sec:alg} give the placement and dynamic program.
Section~\ref{sec:correct} proves the guarantee and constructs the processor sets.
Section~\ref{sec:time} gives the arithmetic implementation.
Appendices~\ref{app:checks} and~\ref{sec:bit} verify the constants and prove
the bit bound.

\section{Algorithm for a trial horizon}\label{sec:bands}

Fix a trial makespan $T>0$. A \emph{witness} is a feasible schedule of
length at most $T$. Our algorithm searches for a schedule that may be longer.
We prove two properties. Every $T\ge\OPT$ admits an accepting branch.
For every $T>0$, any accepting branch gives a schedule of length at most
$(3/2+10/M)T$, where $M$ is the grid parameter defined below. The witness
is used only to establish the first property.

Let $\mathcal J$ be the set of jobs. Divide all times by $T$, retaining the
symbols $p_j$ and $s_j$ for the scaled values, and put $w_j=d_j/m$. Define the area of a
job set by $\area(S)=\sum_{j\in S}p_j w_j$. Reject if $\max_j p_j>1$ or $\area(\mathcal
J)>1$. In any feasible placement the sum of the simultaneous widths is at most one.
Section~\ref{sec:correct} converts this condition into fixed processor sets.

\paragraph{Four jobs at a trial horizon.}
Let $m=8$ and let the pairs (duration, demand) of jobs $A,B,C,D$ be
$(6,5),(4,3),(2,3),(2,8)$. Their processor work is $64$, so every schedule takes at least
$64/8=8$ time units. Figure~\ref{fig:example} attains this bound. At the trial $T=8$, job
$A$ has normalised duration $3/4$ and width $5/8$. It must cross the midpoint of any
schedule of length one. Jobs $A$ and $D$ both require more than half of the processors,
so their intervals must be disjoint. Jobs $B$ and $C$ fit successively beside $A$. All
four normalised durations are multiples of $1/4$, so the rounding
below leaves them unchanged.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.00cm,y=.31cm,font=\small]
\foreach \x/\y/\u/\v/\job/\col in {0/0/6/5/A/lightfill,0/5/4/8/B/halffill,4/5/6/8/C/halffill,6/0/8/8/D/lightfill}{
 \filldraw[fill=\col,draw=black] (\x,\y) rectangle (\u,\v);
 \node at ({(\x+\u)/2},{(\y+\v)/2}) {$\job$};}
\draw[->](0,0)--(8.7,0) node[right]{time};
\foreach \a in {0,4,6,8}{\node[below] at (\a,0){\a};}
\node[left] at (0,2.5){processors 1--5};
\node[left] at (0,6.5){processors 6--8};
\end{tikzpicture}
\caption{An optimal schedule. Releasing three processors when $B$ finishes permits $C$ to
start at time four. All eight are available to $D$ at time six.}\label{fig:example}
\end{figure}

\paragraph{Parameters of the trial.}
Only the grid parameter $M$ grows with $1/\ee$.
The numbers of duration levels, block pairs per piece and slots per flexible
block are absolute constants. Set
\[
 w_0=1/4096,\quad \theta=2^{-16},\quad\beta=2^{-14},
 \quad\gamma=5461/32768 .
\]
Widths up to $w_0$ are narrow, widths in $(w_0,1/2]$ are medium and widths above $1/2$
are serial. Two serial jobs cannot overlap. The reserve for narrow jobs has width
$r=127/512$.
The half-width reserve has length $\gamma$. The constants $\theta$ and
$\beta$ control, respectively, the duration we set aside in grouping
and the permitted variation in available width.

Take $M$ to be the smallest power of two at least $\max\{32,14/\ee\}$. Doubling finds it
in $O(\log(2k))$ steps, and $M=O(k)$.

Let $R_S=2^{39}$, $R_N=2^{20}$, $Q=K_f=2048$ and $J_*=1536$. At level $i=0,\ldots,J_*-1$
set $\Delta_i=2^{-15-i}$, $\delta_{S,i}=\Delta_i/R_S$ and
$\delta_{N,i}=\delta_{S,i}/R_N$.
We charge nonserial jobs by their area and serial jobs by the number of
endpoints they can introduce. More precisely, define
\begin{align*}
 X_i&=\sum_{w_j\le1/2,\ \delta_{N,i}<p_j\le\Delta_i}p_jw_j,\\
 t_i&=\#\{j:w_j>1/2,\ \delta_{S,i}<p_j\le\Delta_i\},&
 y_i&=t_i\delta_{S,i}.
\end{align*}

Write $s_0=\log_2(R_SR_N)=59$ and $\alpha=s_0/4$. Choose the first minimiser of
$X_i+\alpha y_i$, and suppress its subscript.
\begin{lemma}[Overlapping bands]\label{lem:overlap}
One has $X+\alpha y\le s_0/J_*$ and $y\le y_*:=4/J_*$.
\end{lemma}
\begin{proof}
A nonserial job belongs to at most $s_0$ half-open dyadic bands. For a serial job of
duration $p$, the charged lower cutoffs $\delta_{S,i}<p$ sum to at most $2p$. Its
contribution to the sum of scores is at most $2\alpha p\le4\alpha p w_j=s_0p w_j$.
Dividing the sum over all levels by $J_*$ gives the claim, since the trial area is at
most one.
\end{proof}

Put $A_0=R_SR_N=2^{59}$ and define
\begin{equation}
 s_*=\Delta/(A_0M),\qquad \sigma=s_*/M,\qquad \mu=\sigma/M .
 \label{eq:cutoffs}
\end{equation}
Here $s_*$ is the length of a packet of tiny serial work, $\sigma$ is its job-duration
cutoff, and $\mu$ is the finest time grid. Table~\ref{tab:classes} gives the full
classification. We call jobs of
duration greater than $\Delta$ \emph{long}. For shorter durations we distinguish
a band of jobs whose treatment depends on width.

\begin{table}[htbp]\centering\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}ll>{\raggedright\arraybackslash}X@{}}
\toprule Width & Original duration & Treatment\\\midrule
Any & $p_j>\Delta$ & Round time. Group huge jobs by finishing time and place the other long jobs individually or in copies.\\
$w_j\le1/2$ & $\delta_N<p_j\le\Delta$ & Set aside in the two reserves.\\
$w_j>1/2$ & $\delta_S<p_j\le\Delta$ & Round time and place the band jobs individually.\\
$w_j>1/2$ & $\sigma<p_j\le\delta_S$ & Round time. Guess jobs crossing a piece boundary and assign the others by dynamic programming.\\
$w_j>1/2$ & $p_j\le\sigma$ & Form packets and recover whole jobs.\\
$w_0<w_j\le1/2$ & $p_j\le\delta_N$ & Group service by width and fill columns by whole jobs.\\
$w_j\le w_0$ & $p_j\le\delta_N$ & Fill shelves in the remaining capacity.\\
\bottomrule\end{tabularx}
\caption{The last two rows are the \emph{short} jobs. The fourth and fifth rows are
the \emph{intermediate} and \emph{tiny} serial jobs, respectively.}\label{tab:classes}
\end{table}

Round all long jobs and all serial jobs of duration greater than $\sigma$ upwards. For
$q/2<p_j\le q$, $q=2^{-\ell}$, put $g_q=q/M$ and $\widehat p_j=g_q\lceil p_j/g_q\rceil$.
Define
\begin{equation}
 B=1+4/M,\qquad h=B/2,\qquad \omega=h+1/M,\qquad H=B+\omega=3/2+7/M.
 \label{eq:horizon}
\end{equation}
A stretch by $B$ makes room for rounding. To see this, take a unit-horizon witness. Start
a rounded job at the first point of its $g_q$ grid at or after $Bs_j$. Its start delay
and duration increase sum to less than $2g_q\le4p_j/M$, so the new interval lies inside
its stretched old interval. Unrounded jobs start at $Bs_j$ and keep their durations. All
the resulting intervals fit in $[0,B)$. Every rounded grid step is an integral multiple
of $\mu$, since $q>\sigma$ and all scales are dyadic. For an intermediate job, $\widehat
p_j\le q\le\delta_S$ because $\delta_S$ is itself dyadic.

A rounded job of duration greater than $h$ is \emph{huge}. All huge jobs cross $h$ in a
placement through $B=2h$. Their grid is $1/M$, there are at most $M$ distinct durations,
and their total width must be at most one. Reject if it exceeds one. A nonhuge long job
has rounded duration at most $h$.

\subsection{Search, acceptance and output}
A \emph{column} reserves a width for a time interval. Its duration is the
\emph{service} it supplies to jobs of that width. A \emph{configuration}
is a multiset of widths that fit simultaneously. After the preliminary tests,
enumerate the following choices. A failed test discards the current branch.
\begin{enumerate}
\item Enumerate the huge-job placements and the two reserves of Section~\ref{sec:gap}.
  Charge their full widths throughout the specified intervals.
\item Pool the narrowest nonhuge long jobs on each duration scale. Enumerate starts for
  the resulting copies, the other nonhuge long jobs and the $t$ serial band jobs. Cut the
  residual profile into pieces of small variation, then guess the intermediate serial
  jobs crossing their boundaries. Check the grids, horizon, capacities and
  piece bound~\eqref{eq:pieces} as described in Section~\ref{sec:fixed}.
\item In each piece enumerate at most $Q$ successive pairs of critical and flexible
  blocks on the $\mu$ grid. Assign the remaining intermediate jobs and packets of tiny
  serial jobs by dynamic programming. Test for enough area for narrow jobs
  and enough service for medium jobs using~\eqref{eq:area} and~\eqref{eq:loss}
  (Sections~\ref{sec:rotation} and~\ref{sec:alg}).
\item Store the first successful certificate, including the predecessor pointers
  and the basic solution for the service allocation. Reject if all branches fail.
  To expand a certificate, fill the packets, copies and
  service columns with whole jobs. Fill the remaining capacity with narrow jobs. Use the
  reserves for the exceptions and append discarded tiny jobs.
\end{enumerate}
In original units use $T_0=\max\{p_{\max},\sum_jp_jd_j/m\}$. Test $3T_0$ and bisect
$[T_0,3T_0]$ to length $T_0/M$, retaining a successful upper certificate and expanding
the final certificate once. Section~\ref{sec:correct} proves that this works even if a
trial below the optimum accepts.

\section{Reserving a long narrow interval and half-width time}\label{sec:gap}
A reserve charges its width throughout the specified time. Overlapping reserves charge
the sum of their widths.

\begin{lemma}[Two reserves]\label{lem:gap}
An enumerable family of $O(M^2)$ choices specifies all huge-job intervals and two
reserves in $[0,H)$. The first reserve $I$ has width $r$ and length $h$. The second
reserve $J$ has width $1/2$ and consists of at most two intervals of total length
$\gamma$. Huge jobs and $I$ use the $1/M$ grid. The endpoints of $J$ need only lie on the
finer $\mu$ grid. If a unit-horizon witness exists, some choice permits a simultaneous
placement of all remaining jobs on their individual start grids.
\end{lemma}

We prove \cref{lem:gap} in three steps. We first choose two provisional
completion times from the load of the witness. We then show how to recover
the relevant assignments by guessing a constant number of width budgets.
Finally we locate the reserves in the resulting schedule.

\subsection{Moving the early and late jobs}
In the placement through $B$, call jobs starting before $h$ early and the others late.
For $h\le u\le B$ let $P_{\mathrm{early}}(u)$ be the total width of early jobs finishing
strictly after $u$, including huge jobs. Put
\[
 t_a=\min\{u\in[h,B]:P_{\mathrm{early}}(u)\le a\},\qquad
 t_+=t_{3/4},\quad t_0=t_{1/2},\quad t_-=t_{1/4}.
\]
This profile is nonincreasing, so $t_+\le t_0\le t_-$ and $P_{\mathrm{early}}(u)>a$ on
$[h,t_a)$. Write $t^\uparrow=\lceil Mt\rceil/M$.

For $1/M$ grid points $h\le\tau\le\xi\le B$, initially delay each huge job to the first
of $\tau,\xi,B$ at or after its completion. Keep all other early jobs fixed and move
every late job right by $\omega$. These moves respect all start grids, since $\omega$ is
a multiple of
$1/M$ and each $g_q$ divides $1/M$. Before $h$ the load can only decrease. Throughout
$[h,\tau)$ all active jobs were present at the original midpoint. The load on
$[\tau,\xi)$ is at most $P_{\mathrm{early}}(\tau)$, and that on $[\xi,B)$ is at most
$P_{\mathrm{early}}(\xi)$. After $B$ only translated late jobs run. At time $z$ their
load is zero if $z-\omega<h$, and at most $1-P_{\mathrm{early}}(z-\omega)$ otherwise.

\subsection{Guessing the huge jobs}
Use $p$ for a huge job's rounded duration. Jobs with $p>\xi$ must initially finish at
$B$. Of the others, guess the initial endpoint individually for each job of width greater
than $\kappa$, where
\[
 K_H=4096,\qquad \kappa=1/(32768K_H).
\]
There are at most $1/\kappa$ such jobs. Divide the remaining jobs into two lists. The
list with $p\le\tau$ uses endpoints $\tau,\xi,B$, and the list with $\tau<p\le\xi$ uses
only $\xi,B$. Count coincident endpoints once. Within each list order jobs by
nonincreasing rounded duration, breaking ties by input index.

For each nonempty list concatenate its widths along a line of length $U\le1$ and divide
the line into $K_H$ equal bands. Set aside jobs strictly crossed by a boundary and whole
jobs in the first band. In each subsequent band guess a width budget for each permitted
endpoint, a multiple of $\kappa$ between zero and one. For each endpoint in turn assign
the longest prefix of the remaining whole jobs that fits its budget. Set aside the rest.
All set-aside jobs finish at
\[
 E=\xi+h,\qquad I=[\xi,E).
\]

For the witness, use the portions of jobs in the preceding band as supply. Round their
total width at each initial endpoint down to a multiple of $\kappa$ to get its budget.
Every receiving job is no longer than any predecessor portion. Ending at the same time,
its interval is contained in the interval of every such portion with that endpoint.
Different receiving bands use disjoint predecessor bands. Thus in each list separately
the retained jobs are pointwise dominated by that list's initial load.

If any whole jobs remain in a receiving band, each budget has less than $\kappa$ unused
and lost less than $\kappa$ by rounding. Since the whole jobs have total width at most
$U/K_H$, the remainder has width less than $6\kappa$ for three budgets and $4\kappa$ for
two. Including first bands and crossed jobs, the total set-aside width is at most
\begin{equation}
  2/K_H+12K_H\kappa<1/1024.\label{eq:huge-rem}
\end{equation}
These jobs start no earlier than $h$ because $p\le\xi$. Thus feasibility before $h$
follows from domination, and on $[h,\tau)$ it follows again from the original midpoint
load. The jobs of duration at most $\tau$ set aside for $E$ start no earlier than
$E-\tau$.

\subsection{Choosing the reserves}
We use $r+1/1024<1/4$ and $3\gamma+2/M\le h$.

\begin{enumerate}[label=\textup{(\roman*)}]
\item If $t_0\ge h+\gamma$, choose $\tau=\xi=t_+^\uparrow$ and $J=[B,B+\gamma)$. Before
  $B$ the initial free width on $I$ is at least $1/4$. On $I$ after $B$ any translated
  late job refers to a time $z-\omega<\xi-1/M\le t_+$, leaving free width at least $3/4$.
  Both bounds cover the reserves and the set-aside load. On $J$ after $E$ only the
  half-width reserve is needed, and $z-\omega<h+\gamma\le t_0$ guarantees it.

\item Otherwise choose $\tau=t_0^\uparrow$ and $\xi=t_-^\uparrow$. On $[\xi,B)$ the
  initial free width is at least $3/4$. On $[B,E)$ any translated late job refers to a
  time $z-\omega<\xi-1/M\le t_-$, giving free width at least $1/4$. Hence $I$ fits
  throughout, and we may reserve half the width on $[\xi,B)$ as well, even after charging
  \eqref{eq:huge-rem}.

On $[\tau,\xi)$ the initial load is at most $1/2$, so the set-aside jobs fit. We can also
reserve half the width from $\tau$ to $E-\tau$ if $E-\tau>\tau$. Indeed $E-\tau\le\xi$,
and every huge job of duration greater than $\tau$ was active throughout $[\tau,\xi)$ in
the initial placement. Together these jobs can contribute no more than their initial load
there, even including the set-aside jobs. For durations at most $\tau$ the retained jobs
are dominated separately, and the set-aside jobs start at or after $E-\tau$. The total
load on this first interval is therefore at most $P_{\mathrm{early}}(\tau)\le1/2$.

Put $b=\min\{\gamma,\max\{0,E-2\tau\}\}$ and take
\[
 J=[\tau,\tau+b)\ \cup\ [\xi,\xi+\gamma-b).
\]
Figure~\ref{fig:reserves} shows the case $0<b<\gamma$. The two available
lengths suffice because $\tau\le h+\gamma+1/M$ gives
\[
 \max\{0,E-2\tau\}+B-\xi\ \ge\ 3h-2\tau\ \ge\ h-2\gamma-2/M\ \ge\ \gamma .
\]
\end{enumerate}

Enumerate both patterns and all $1/M$ grid pairs $(\tau,\xi)$, discarding invalid
intervals and choices exceeding capacity. The endpoints of $J$ are determined by these
choices. They lie on the $\mu$ grid since both $1/M$ and $\gamma$ are multiples of $\mu$.
Thus $M$ need not be a multiple of the denominator of $\gamma$. The number of budget
vectors and individual assignments is bounded by an absolute constant. This proves
Lemma~\ref{lem:gap}. In the resulting witness every other job keeps its early or
translated late position.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=11cm,y=.55cm,font=\footnotesize]
\draw[->] (0,0)--(1.09,0) node[right]{time};
\foreach \x/\s in {.07/{h},.20/{\tau},.33/{E-\tau},.46/{\xi},.57/{B},.96/{E}}{
 \draw[gray!60,densely dotted] (\x,-.15)--(\x,4.2);
 \node[below] at (\x,-.12){$\s$};}
\filldraw[fill=halffill,draw=halfcolor] (.20,.48) rectangle (.33,1.08);
\filldraw[fill=halffill,draw=halfcolor] (.46,.48) rectangle (.50,1.08);
\node[anchor=west,fill=white] at (.51,.78){$J$, width $1/2$};
\filldraw[fill=lightfill,draw=deep] (.46,1.43) rectangle (.96,2.03);
\node at (.71,1.73){$I$, width $r$};
\draw[deep,line width=2pt] (.33,2.63)--(.96,2.63);
\node[anchor=east,fill=white] at (.32,2.63){$p\le\tau$};
\draw[deep,line width=2pt] (.14,3.54)--(.96,3.54);
\node[anchor=east,fill=white] at (.13,3.54){$p>\tau$};
\end{tikzpicture}
\caption{Case (ii) with both parts of $J$ nonempty. The lines show two jobs set aside for
$E$. Only the longer job can overlap the first part of $J$, where it was already charged
in the initial placement.}\label{fig:reserves}
\end{figure}

\paragraph{Why a fourth completion time helps.}
Take two jobs of duration $p=h+1/M$ and width $3\kappa/4$, and a third of duration one
and width $1/2-\kappa$. Choose $m$ divisible by $4/\kappa$. Start the first and third
jobs at zero and the second at $1-p$. This unit-horizon witness gives rounded completions
$p,B-2/M,1$, respectively. The early load drops from $1/2+\kappa/2$ to $1/2-\kappa/4$ at
$p$. Hence $t_+=h$, $t_0=p$ and $t_-=1$. Case (ii) gives $\tau=p$, $\xi=1$ and
$J=[p,p+\gamma)$. Assigning both small jobs to $B$ would leave less than half the width
free on $J$. Instead each crosses a band boundary and finishes at $E$, so the load on $J$
is only $1/2-\kappa$.

\section{Fixing long intervals and exposing monotone capacity}\label{sec:fixed}
For each huge-job placement charge the two reserves and the actual huge-job widths. On
each duration scale we replace narrow long jobs by a bounded number of copies and retain
their lists for recovery. This makes every other long interval eligible for individual
enumeration.

\subsection{Pooling the narrowest jobs on each scale}
Choose absolute constants
\[
K=128,\qquad \eta=2^{-6},\qquad c=2^{-18}.
\]
On each dyadic scale $q$ used by nonhuge long jobs, the integer $i_q=\log_2(q/\Delta)$ is
at least one, since $p_j>\Delta$. Put
\[
   \zeta_q=c\,2^{-\lfloor i_q/2\rfloor},\qquad \alpha_q=\eta\zeta_q .
\]
Thus $c\sqrt{\Delta/q}\le\zeta_q\le \sqrt 2 c\sqrt{\Delta/q}$, and $\sum_q\zeta_q\le3c$
because $i_q$ starts at one, giving $c$ once and each smaller dyadic term at most twice.
Every nonhuge long job of width $>\alpha_q$ is an individual explicit job with its
rounded duration, exact width, and start grid $g_q$. For the jobs on this scale of width
at most $\alpha_q$, use the following construction. They are all narrow.

Order them by nonincreasing rounded duration, breaking ties by input index, and
concatenate their \emph{widths} on an auxiliary line of length $W_q$. Partition the line
into $K$ equal bands when $W_q>0$. Set aside all jobs crossed strictly by a band boundary
and all jobs wholly in the first band. For each subsequent band containing whole jobs,
let $W$ be the sum of their widths and let $p$ be the largest of their rounded durations.
Request
\begin{equation}
       N_{\mathrm{copy}}=\max\{0,\lfloor W/\zeta_q\rfloor-2\lfloor H/p\rfloor\}
       \label{eq:pool}
\end{equation}
explicit copies of width $\zeta_q$, duration $p$, and grid $g_q$. Store the band's list
of whole original jobs for recovery. A copy reserves its full width and time even if it
is ultimately filled only in part.

\begin{lemma}[Grouping narrow long jobs]\label{lem:pool}
In a feasible witness the copies can be placed so that at every time their
total width is at most that of the pooled jobs they replace. After the
copies are filled, the uncovered jobs, including those set aside from the
pools, have total original area at most
\[
 \Theta_P=2/K+12Kc+(1+2/32)\eta+2K\eta c .
\]
\end{lemma}
\begin{proof}
For a band with parameters $(W,p)$, take exactly $W$ width from the portions of jobs in
its preceding band, including portions cut by auxiliary boundaries. Every such portion
was assigned a grid start in the witness and had rounded duration at least $p$. Take its
first $p$ time units. Contributions from different receiving bands use disjoint portions
of their predecessors. Width can be split in this existence argument. This gives a
fractional supply of total width $W$ at grid starts and below the old load.

Group the starts into buckets $[bp,(b+1)p)$. There are at most $\lfloor H/p\rfloor$
buckets since starts are at most $H-p$. In each bucket concatenate the supply in start
order and cut it into full strips of width $\zeta_q$ and a possible remainder. For $j$
full strips place a copy at the last start of strip $i$ for every adjacent pair
$(i,i+1)$, $1\le i<j$. This loses less than two copies per bucket relative to the
fractional count, so we may keep exactly the number in~\eqref{eq:pool}.

Before $(b+1)p$ no interval in this bucket has ended. Charge each active copy to the
first strip of its pair, which has already started in full. From $(b+1)p$ onward all
intervals have started. Charge each active copy to its second strip, which finishes no
earlier than the copy. At either time the charged strips are disjoint. This proves
pointwise domination, including at ties.

To recover actual jobs, fill each copy in band order with whole jobs side by side until
the next job does not fit. Every job has width at most $\eta\zeta_q$ and rounded duration
at most $p$. If jobs remain, each closed copy wastes less than $\eta\zeta_q$. The
remaining area in this band is bounded by
\[
            (2H+p)\zeta_q+\eta pW .
\]
Indeed $W-N_{\mathrm{copy}}\zeta_q\le\zeta_q(1+2H/p)$ and $N_{\mathrm{copy}}\zeta_q\le
W$. The first term sums to at most $12Kc$ since $2H+p\le2H+h\le4$ and
$\sum_q\zeta_q\le3c$. For the second, charge each $pW$ to disjoint predecessor portions
of rounded duration at least $p$. Their total rounded area is at most $1+2/M$ since
$\widehat p_j\le(1+2/M)p_j$. These area bounds apply whether or not a witness exists. The
first bands cost at most $\sum_q qW_q/K\le2/K$ by $p_j>q/2$. Boundary jobs cost at most
$\sum_q Kq\alpha_q\le2K\eta c$, since $\zeta_q\le c$ and $\sum_q q\le2$.
\end{proof}

\subsection{Constructing the pieces without cutting at every huge start}

Since $i_q\ge1$, we have $q\zeta_q/2\ge c\Delta$. Every individual nonhuge long job has
original area greater than $\eta c\Delta$, and every copy has area at least $c\Delta$.
The copies have total area at most $1+2/M\le2$ by the preceding charge. Thus there are at
most $C_1/\Delta$ such objects for $C_1=1/(\eta c)+2/c$. Enumerate their starts on their
respective grids. Also enumerate starts for the serial jobs in $(\delta_S,\Delta]$. There
are exactly $t=y/\delta_S$ such jobs. Discard placements outside the horizon or above
capacity after charging the huge jobs and both reserves.

Cut $[0,H)$ at the endpoints of the individually placed objects and band jobs, the ends
of the huge jobs, and the endpoints of the reserves. Between these cuts huge starts are
the only events, so the available width can only decrease. Within each such interval
start a new piece whenever the available width has fallen by more than $\beta$ from the
value at the start of its current piece. Use the post-event value at the new start. The
total of the decreases due to huge starts is at most their total width, at most one. Thus
the extra cuts number at most $1/\beta$. A piece contains its left endpoint and excludes
its right endpoint. All pieces now have a nonincreasing available width with variation at
most $\beta$.

Guess the intermediate jobs strictly crossing at least one of these cuts and their grid
starts. At each cut, allow either no crossing or one strictly crossing
serial job. Repeated occurrences of the same job must specify the same start.
Check the crossings, horizon and capacity, fix those jobs once each, and
add their endpoints as cuts. An unguessed intermediate
in the witness lies wholly within one of the refined pieces. It stayed within an old
piece, and crossing an endpoint of a newly fixed serial job would force it to overlap
that job. The newly fixed load is constant within each refined piece. Write $B_0$ for
their number and $a(t)$ for the capacity left by all fixed loads and reserves.

Put $A=2C_1+20+\lceil1/\beta\rceil$. Before the crossing guesses there are at most
$A/\Delta+2t$ pieces. The constant $20$ covers the horizon, at most four huge completion
times and at most six reserve endpoints. The $2t$ accounts for the endpoints of the fixed
serial band jobs. A further serial job strictly crossing any of those endpoints would
overlap the fixed job for positive time, so all crossing guesses can be charged to at
most $A/\Delta$ other cuts. After their endpoints are introduced,
\begin{equation}
 B_0\le 3A/\Delta+2t,\qquad B_0\delta_S\le Z:=g+2y,\qquad g=3A/R_S.
 \label{eq:pieces}
\end{equation}
On any refined piece the capacity $a(t)$ is nonincreasing. Its minimum $a_{\min}$
satisfies $a(t)\le a_{\min}+\beta$. Every change of capacity is on the $\mu$ grid.

\section{A cyclic rearrangement on a monotone piece}\label{sec:rotation}
First group the short medium-width jobs. Define $K_s=\lceil1/(w_0\theta)\rceil$. In order
of nonincreasing width, concatenate their processing times on an auxiliary line of length
$P\le1/w_0$. If $P>0$, divide the line into $K_s$ equal segments. Put aside jobs crossed
strictly by a boundary and jobs wholly in the first segment. Their duration is at most
$P/K_s+K_s\delta_N\le\theta+K_s\delta_N$. Each nonempty later group $i$ of whole jobs is
assigned its maximum width $b_i$ and total duration $P_i$. There are $s\le K_s$ such
groups. The predecessor segment contains at least $P_i$ duration, all at widths at least
$b_i$. Serving group $i$ during that much predecessor time gives a pointwise feasible
replacement in a witness. This is the processing-volume grouping of \cite{kr,spaa}.
Fractional service divides processing time. At each instant, each active column consumes
its full width. We will restore the original jobs in these columns.

A configuration $C\in\mathbb Z_{\ge0}^s$ specifies $C_i$ simultaneous columns of width
$b_i$. Its demand is $\dem(C)=\sum_i b_iC_i\le1$. Include the empty configuration. There
are at most $q_0=1/w_0-1$ columns at once, since $b_i>w_0$. The family $\mathcal C$ has
size at most $N_C=\binom{K_s+q_0}{q_0}$.

Consider a single refined piece $[u,v)$ from Section~\ref{sec:fixed} in the witness.
Ignore the short narrow jobs during the rearrangement. Their area will be accounted for
in Section~\ref{sec:correct}. An unguessed intermediate job or a portion of a tiny serial
job is \emph{critical in this piece} when its width exceeds $a_{\min}$. It can coexist
with no medium column, since $a(t)-a_{\min}\le\beta<w_0$. Call all remaining time
\emph{flexible}, including time with no serial job. Any serial job on flexible time fits
even at $a_{\min}$ if run alone. For the existence proof only, tiny jobs may be cut.
Intermediate jobs stay whole.

\begin{lemma}[Cyclic rearrangement]\label{lem:rotate}
Fix any integer $Q\ge1$. In each piece one can form at most $Q$ successive pairs of
blocks, a critical block followed by a flexible block, allowing empty blocks. Every
unguessed intermediate job remains whole. The critical blocks run serial work in
nonincreasing order of width against the true profile. In each flexible block all
simultaneous serial-work and medium-service pairs fit even at the minimum available
capacity of the block. The lost medium service over all pieces is at most
\[
                 q_0(H/Q+2B_0\delta_S).
\]
The total critical time and the total area of flexible serial work in each original piece
are preserved. The boundaries in this lemma may be real.
\end{lemma}

\begin{proof}
Delete critical time temporarily. Let $x(t)$ be the flexible time elapsed by $t$ and
$P=x(v)$. A flexible intermediate job occupies one interval of length at most
$a=\delta_S$ on this axis. If $P=0$, use one critical block. In any critical block,
sorting by decreasing width gives an earliest-deadline order. The deadline for width $w$
is the end of the prefix with capacity at least $w$. The total time at widths at least
$w$ fits in this prefix, so the sorted order meets all deadlines.

For $P>0$, put $d_0=P/Q$. Rotate the first $b$ units of flexible time to the end and
erase only their medium service. Choose $b=\min\{P,d_0+a\}$, advancing to the end of a
flexible intermediate job if this cuts its interior. Thus $b\le d_0+2a$ and either $b=P$
or $b\ge d_0+a$. No whole job is split by the rotation.

On the rotated axis move each tentative cut $i d_0$ left to the start of any intermediate
job whose interior it meets. The resulting cuts $y_0=0\le\cdots\le y_Q=P$ satisfy
$y_{i+1}-y_i\le d_0+a$. Lift these cuts to the original axis by $x(t_i)=y_i$, taking the
first point of a plateau at internal cuts and $t_0=u,t_Q=v$. This choice never splits a
critical job. In $[t_i,t_{i+1})$ put that window's critical work first in decreasing
width, then the rotated segment $[y_i,y_{i+1})$. The lengths add up exactly. Moving
critical work to the front is feasible by the prefix condition above.

An unwrapped point $z$ of this segment came from flexible coordinate
$z+b\ge y_i+d_0+a\ge y_{i+1}$, hence from time at or after $t_{i+1}$. Its serial width
and configuration fit even at the minimum capacity of the new flexible block by
monotonicity. Wrapped work fits everywhere in the piece without medium service. We lost
at most $P/Q+2\delta_S$ time in the piece. Summing and multiplying by $q_0$ proves the
claim.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.02cm,y=.77cm,font=\footnotesize]
  \node[left] at (0,2.7) {flexible time};
  \node[left] at (0,1.35) {after rotation};
  \foreach \y/\a/\b/\c/\d in
    {2.7/halffill/halfcolor/lightfill/deep,1.35/lightfill/deep/halffill/halfcolor}{
    \filldraw[fill=\a,draw=\b] (0,\y-.34) rectangle (5,\y+.34);
    \filldraw[fill=\c,draw=\d] (5,\y-.34) rectangle (10,\y+.34);
  }
  \foreach \x/\y/\i in {1/2.7/1,4/2.7/2,8/2.7/3,3/1.35/3,6/1.35/1,9/1.35/2}{
    \draw[thick] (\x,\y-.34) rectangle (\x+1,\y+.34);
    \node at (\x+.5,\y) {$j_{\i}$};
  }
  \node[above] at (2.5,3.05) {prefix $b=5$};
  \node[above] at (7.5,3.05) {remaining flexible time};
  \foreach \x/\t in {3/3.33333,6/6.66667}{
    \draw[densely dashed] (\t,1.02)--(\t,.61);
    \draw[->,semithick] (\t,.61)--(\x,.61);
    \draw[densely dotted] (\x,1.02)--(\x,.15);
  }
  \draw[->] (0,.15)--(10.4,.15) node[right]{time};
  \foreach \x/\nm in {0/0,3/{y_1=3},5/5,6/{y_2=6},10/{P=10}}{
    \draw (\x,.07)--(\x,.23);
    \node[below] at (\x,.06) {$\nm$};
  }
\end{tikzpicture}
\caption{Rotation for $P=10$ and $Q=3$. The outlined intervals are the
three intermediate jobs. The arrows move the cuts from $10/3$ and $20/3$
to the starts of $j_3$ and $j_1$. Only the blue part retains its medium
service.}\label{fig:rotation}
\end{figure}

\paragraph{Moving cuts to job boundaries.}
Measure time in units of $\delta_S$. Take a piece $[0,12)$ with available width $A+\beta$
before time $4$, $A+\beta/2$ on $[4,8)$, and $A=3/4$ afterwards. Critical jobs of widths
$A+\beta$ and $A+\beta/2$ occupy $[1,2)$ and $[6,7)$. Deleting them leaves $P=10$
flexible units. Put three flexible intermediate jobs $j_1,j_2,j_3$ in flexible
coordinates $[1,2)$, $[4,5)$ and $[8,9)$. Their widths can all be $A-1/16$, leaving room
for a medium column of width $1/16$. Figure~\ref{fig:rotation} shows the construction
with $Q=3$. The tentative rotation length $P/Q+1=13/3$ cuts through $[4,5)$, so the
rotation advances to $b=5$.
\[
\begin{array}{c|rrrr}
  i                &0&1&2&3\\ \hline
  i d_0\text{ before adjustment}&0&10/3&20/3&10\\
  y_i\text{ after adjustment}    &0&3&6&10\\
  t_i\text{ in the piece}        &0&4&8&12
\end{array}
\]
The cuts at $10/3$ and $20/3$ both hit a rotated intermediate job. Taking $y_1=3$ and
$y_2=6$ keeps them whole. The critical jobs now occupy $[0,1)$ and $[4,5)$. The three
flexible blocks are $[1,4)$, $[5,8)$ and $[8,12)$. The five unwrapped flexible units
carry their former medium service. The five wrapped units retain their serial work.

\section{Packets and block assignments}\label{sec:alg}
Enumerate at most $Q$ successive pairs of critical and flexible blocks in each refined
piece. Guess boundaries on the $\mu$ grid, preserving the endpoints of the piece. This
includes rounding every boundary of Lemma~\ref{lem:rotate} down, with the same floor on
both sides of each cut. Ignore zero-length blocks. In a flexible block $e$ of length
$\ell_e$ use the constant allowance $a_e=\min_{t\in e}a(t)$. This minimum cannot decrease
on flooring, since the profile is nonincreasing within the piece. No medium or short
narrow job is assigned to a critical block.
The coarser start grids $g_q$ are used to enumerate fixed jobs.
The remaining intermediate jobs may start anywhere on the $\mu$ grid.

\subsection{Replacing tiny serial jobs by packets}
Put $D=2QB_0$, an upper bound on the number of blocks before flooring. Order tiny serial
jobs by nonincreasing width, breaking ties by input index. Concatenate their durations on
a line of length at most two and cut it into full packets of length $s_*$ and a final
remainder. Give each full packet the maximum width of its portions. Discard the first
$D+1$ full packets (or all if fewer), the remainder, and every original job strictly
crossed by a packet boundary. Keep each surviving packet at its full length, including
any vacated portions. The whole jobs it contains can run consecutively.
Use prefix sums to check that the discarded duration is at most $3/M$.
The bound proved in Section~\ref{sec:constants} ensures this test passes
on the branch derived from a witness.

\begin{lemma}[Packet matching]\label{lem:packets}
In the real blocks of Lemma~\ref{lem:rotate}, whole packets can replace the fractional
tiny work so that in each block, for every $w$, the serial duration of width at least $w$
does not increase. The discarded original duration is at most $(D+2)s_*+(2/s_*)\sigma$.
\end{lemma}
\begin{proof}
In each block order its tiny portions by decreasing width and divide their time into full
lengths $s_*$, ignoring the tail. Give each such length the minimum width of its portions
as allowance. If $P_b(w)$ is the tiny duration of width at least $w$ in block $b$, there
are exactly $\lfloor P_b(w)/s_*\rfloor$ allowances at least $w$ there. Before deletion at
most $\lceil\sum_b P_b(w)/s_*\rceil$ packets have width at least $w$. Deleting the widest
$D+1$ covers all rounding losses simultaneously, since
\[
 \left\lceil\frac{\sum_b P_b(w)}{s_*}\right\rceil-(D+1)
 \le \sum_b\left\lfloor\frac{P_b(w)}{s_*}\right\rfloor .
\]
Hence matching in decreasing order assigns every retained packet to an
allowance at least its width. This assigns packets to blocks, leaving their
execution order free. The prefix and tail cost at most $(D+2)s_*$ time.
At most $2/s_*$ boundaries cross a job, each of duration at most $\sigma$.
\end{proof}

\subsection{One time counter per block}
In a flexible block the serial jobs will run consecutively from its left endpoint, in
decreasing width, followed by idle time of width zero. Denote the resulting nonincreasing
width profile by $f_e$. Divide the block into $K_f$ equal half-open slots $L$ of length
$\ell_e/K_f$. A job may span several slots without interruption. Write $v_L$ for the
width at the left endpoint of $L$, its maximum. The slot label is the largest
configuration demand at most $a_e-v_L$. The empty configuration ensures this label exists
whenever the serial work fits. The label determines all compatible configurations.

\begin{lemma}[One-slot shift]\label{lem:shift}
Suppose configurations fit alongside $f_e$ under allowance $a_e$. Charging $v_L$
throughout each slot increases the serial area by at most $\ell_e/K_f$. One can keep
compatible configurations with a loss of medium area at most $\ell_e/K_f$.
\end{lemma}
\begin{proof}
The difference between upper and lower sums of the decreasing profile is at most the slot
length times its total drop, at most $\ell_e/K_f$. Shift every configuration one slot to
the right, discard the last slot's configurations, and leave the first slot empty. Each
former serial width was at least the maximum in the next slot, so every shifted
configuration fits. The discarded demand was at most one.
\end{proof}

\paragraph{What a label records.}
For example, suppose $a_e=1$ and the only medium widths are $1/5$ and
$3/10$. The serial samples $3/5$ and $7/12$ both give the label $2/5$.
In either case two columns of width $1/5$ fit and a pair of widths
$1/5$ and $3/10$ does not. The second sample leaves more area for narrow jobs. We
therefore store the label in the state and charge the sampled
area to the cost of the path reaching that state.

\paragraph{Transitions.}
Process the unguessed intermediate jobs and retained packets together in nonincreasing
width, with a fixed tie order. A state contains an elapsed time $x_b$ in units of $\mu$
for each block $b$ and the labels of the flexible slots whose left endpoints have already
been covered. Start with zero times and no labels. For a job of width $w$ and duration
$p^*$ (rounded or $s_*$), try appending it at the left endpoint of each block plus $\mu
x_b$. Require completion within that block.
\begin{itemize}
\item In a critical block check $w$ against the true capacity throughout the proposed interval.
\item In a flexible block $e$ require $w\le a_e$. Set the label of each slot whose left
  endpoint lies in the proposed half-open interval using $v_L=w$. Add $w|L|$ to the path
  cost for every such slot.
\end{itemize}
Increase the chosen counter by $p^*/\mu$, an integer. Retain a minimum-cost predecessor
for each state. Future placements and their added costs depend only on the current
counters and the remaining jobs. Labels already written cannot change, because subsequent
jobs are no wider. At termination use $v_L=0$ for all unwritten slots and set their
labels accordingly. The cost $V=\sum_L v_L|L|$ is the only further information about the
serial widths needed in the tests below. Thus merging paths with identical states
preserves the best area bound for every continuation.

\subsection{Testing and restoring service}
Write $S_N$ for the short narrow jobs and $\mathcal F$ for the flexible blocks. Test
\begin{equation}
 \area(S_N)\le\sum_{e\in\mathcal F} a_e\ell_e - V - \sum_i b_iP_i
           + H(\beta+1/K_f)+QB_0\mu .                 \label{eq:area}
\end{equation}
For each slot $L$ and each configuration $C$ of demand at most its label, let
$y_{LC}\ge0$ be its running time. Minimise the omitted medium area $\sum_i b_i u_i$
subject to
\begin{align}
 \sum_C y_{LC}&=|L| &&\text{for each slot }L,\label{eq:length}\\
 \sum_{L,C} C_i y_{LC}+u_i&=P_i,\qquad u_i\ge0 &&(1\le i\le s).\label{eq:service}
\end{align}
The empty configuration makes this linear program (LP) feasible by taking $u_i=P_i$ for
all $i$. Retain an optimal basic solution. Accept a terminal state if it
passes~\eqref{eq:area} and its objective satisfies
\begin{equation}
 \sum_i b_i u_i\le \Lambda:=2H/Q+(2+\chi_G)Z,\qquad
 \chi_G=Q/(R_NM^3).                                  \label{eq:loss}
\end{equation}
An optimal basic solution exists. Indeed the feasible set is bounded, since
each configuration time is bounded by its slot length and $0\le u_i\le P_i$.
Among all optima choose one with the fewest positive variables. If their
columns were dependent, we could perturb these variables in both directions
along a nonzero null vector. Optimality forces the objective to be constant
along this line. Continuing until a variable vanishes contradicts minimality.
The positive columns are therefore independent. The empty configuration in
each slot and the variables $u_i$ give a full set of unit columns, so we
can extend the independent columns to a basis.

Widths occur only in the compatibility tests and objective. The constraint matrix
consists of small integers. In particular, two paths with the same terminal labels give
the same linear program.

Recover serial starts from the predecessors. In each slot concatenate the configurations
for their prescribed times. For each occurrence of type $i$ allocate one column of width
$b_i$ for the configuration's duration. Fill each type's columns from its retained list,
closing a column when the next whole job does not fit. Charge the full columns and the
sampled serial width $v_L$. A change of serial job inside a slot does not interrupt any
medium column.

Fill the residual constant-capacity intervals with short narrow jobs by Next Fit
Decreasing Height (NFDH)~\cite{nfdh}, using processor width as base. In each interval of
width greater than $w_0$, start a shelf if the next job fits in the remaining time. Place
successive jobs side by side until the next demand exceeds the remaining width. Advance
by the first job's height. Carry the waiting list into the next interval.
Section~\ref{sec:correct} allows a small upward rounding of shelf heights for the faster
implementation.

\section{Correctness and approximation ratio}\label{sec:correct}

\subsection{Error bounds}\label{sec:constants}
Use $C_1=17301504$, $A=34619412$ and $A_0=2^{59}=R_SR_N$. The choice of $A_0$ satisfies
\[
 A_0\ge 2+2Q(3A+2R_S y_*).
\]
By~\eqref{eq:pieces}, $B_0\Delta\le 3A+2R_S y_*$. Substituting
$\mu=\delta_S/(R_N M^3)$ from~\eqref{eq:cutoffs} gives $QB_0\mu\le\chi_G Z$.
Since $D=2QB_0$ and $\sigma=s_*/M$,
the discarded tiny duration satisfies
\begin{equation}
 (D+2)s_*+(2/s_*)\sigma\le 1/M+2/M=3/M .     \label{eq:errors}
\end{equation}
The number $F$ of positive configuration times in a basic solution, including times
assigned to the empty configuration, is at most the number of rows
in~\eqref{eq:length}--\eqref{eq:service}~\cite{schrijver}. Hence
\begin{equation}
 F\le QB_0K_f+K_s,\qquad F\delta_N\le\chi_C Z+E_N,\qquad
 \chi_C=QK_f/R_N=4,\quad E_N=K_s\delta_N\le\theta .   \label{eq:support}
\end{equation}
These bounds, the band score in Lemma~\ref{lem:overlap} and the recovery estimate in
Lemma~\ref{lem:pool} hold for every accepting branch, even when $T<\OPT$.

\begin{proposition}[Trial guarantee]\label{prop:dual}
If $T\ge\OPT$, at least one branch accepts. Every accepting branch, for every $T>0$,
yields a schedule of the original jobs with makespan at most
$(H+3/M)T=(3/2+10/M)T$, with $H$ as in~\eqref{eq:horizon}.
\end{proposition}

\subsection{Completeness for a feasible horizon}
Use the placements of Lemmas~\ref{lem:gap} and~\ref{lem:pool} and the witness starts of
the serial band and crossing jobs. Replace short medium jobs by their service groups.
Apply the rotation of Lemma~\ref{lem:rotate} and the packet matching of
Lemma~\ref{lem:packets}. Floor block boundaries to the $\mu$ grid.

\paragraph{Keeping serial jobs whole.}
For a critical block $[l,b)$ and width $w$, the old admissible times form a prefix. Its
length dominates the assigned duration at widths at least $w$ by packet matching. This
duration is a grid multiple. Flooring both ends of a prefix preserves every grid multiple
that fit, since
\[
 l+z\mu\le x\quad\Longrightarrow\quad
 \mu\lfloor l/\mu\rfloor+z\mu\le\mu\lfloor x/\mu\rfloor\qquad(z\in\mathbb Z).
\]
The prefix ends at the block end or at a capacity change, and the latter is already on
the grid. The sorted critical list therefore fits by the deadline argument in
Lemma~\ref{lem:rotate}. The same flooring inequality for total serial duration applies in
every flexible block. In particular a vanished block has no assigned serial job.

\paragraph{Keeping medium service.}
In each real flexible block sort the old serial portions by decreasing width, carrying
along their configurations and placing width-zero time last. All pairs fit the common
allowance. Packet matching implies that the new sorted serial profile, extended by zeros,
is pointwise no larger. Indeed, for each threshold its superlevel prefix is no longer.
Keep the configurations at those sorted positions. If flooring shortens the block, delete
only idle serial time at the end, losing at most $\mu$ medium area. If the block grows,
append empty time. This also accounts for vanished blocks. Apply Lemma~\ref{lem:shift} on
each surviving block. The rotation erased configurations of demand at most one for at
most $H/Q+2B_0\delta_S$ time. Thus the omitted area is at most
\[
 H/Q+2B_0\delta_S+QB_0\mu+H/K_f\le\Lambda .
\]
The remaining times and missing service satisfy~\eqref{eq:length}--\eqref{eq:service}.
Minimising the objective can only improve this bound.

\paragraph{Keeping narrow area.}
Let $W_F$ be the total area of flexible serial work before packet replacement. In a piece
of length $l$ and critical duration $L_c$, the original capacity is at most
$a_{\min}+\beta$ and critical work occupies at least $a_{\min} L_c$ area. Integrating
before rotation gives
\[
 \area(S_N)+W_F+\sum_i b_iP_i
       \le\sum_{\mathrm{pieces}} a_{\min}(l-L_c)+\beta H .
\]
The flexible lengths lose at most $Q\mu$ per piece on flooring and $a_e\ge a_{\min}$.
Matching never increases flexible serial area. By Lemma~\ref{lem:shift}, $V\le
W_F+H/K_f$, proving~\eqref{eq:area}. Following these assignments in the table gives the
required labels, and keeping a cheaper path to the same state only helps~\eqref{eq:area}.
This proves completeness.

\subsection{Reconstruction from any accepting branch}
The table checks ensure that the serial intervals fit. Simultaneous jobs inside a copy
and successive jobs inside a packet need only the resources already charged. Discarded
tiny jobs take at most $3/M$ time by~\eqref{eq:errors}.

\paragraph{Shelf bounds.}
For a strip of base $b$, maximum item height $h_{\max}$ and total area
$A'$, NFDH uses height at most $h_{\max}+2A'/b$~\cite{nfdh}. To prove
this, let $h_i$ be the height of shelf $i$, $u_i$ its occupied base and
$x_i$ the base of its first item. The first item of shelf $i+1$ failed
to fit in shelf $i$, so $b<u_i+x_{i+1}$. Every item on shelf $i$ has
height at least $h_{i+1}$. Summing over consecutive shelves gives
\[
 b\sum_{i\ge2}h_i\le
 \sum_{i\ge1}u_i h_{i+1}+\sum_{i\ge2}x_i h_i\le 2A',
\]
where the height after the last shelf is zero. Adding $h_1$ proves the bound
for a nonempty packing.

When the maximum item base is $b_0<b$, one can replace $2A'/b$ by $A'/(b-b_0)$. Every
closed shelf uses more than $b-b_0$ of its base at heights at least the next shelf's
height. For the same reason, if items remain after filling a rectangle of height $l$, the
area packed is at least $(b-b_0)(l-h_{\max})$. To see this, include the first waiting
height as the next shelf height in the sum.

We allow the implementation in Section~\ref{sec:input} to round shelf heights up within
their stated caps. With $\rho=2^{-18}$ this increases the area of any set in a single
packing by at most $2\rho$. Always use original dimensions when passing leftovers to a
different packing.

\paragraph{Medium jobs.}
For a retained type with jobs left over, each column closed with less than $\delta_N$
time unused. Column widths in one configuration sum to at most one. Thus
by~\eqref{eq:loss} and~\eqref{eq:support} the unplaced area of these types is at most
$\Lambda+\chi_C Z+E_N$. The first group and crossed jobs have duration at most
$\theta+K_s\delta_N\le2\theta$ and width at most $1/2$. Medium band jobs add at most $X$
area. All have duration at most $\Delta$.

Pack these jobs with processor width as base in a strip of width $1/2$. If $J$ has two
components, cut the strip at the end of the last shelf fitting in the first component and
start the next shelf in the second. The unused time at the join is at most $\Delta$ if
any shelf remains. With $c_{\mathrm{loss}}=2+\chi_G+\chi_C$, the charge
$2c_{\mathrm{loss}} y$ is covered by $\alpha y$ in the band score. Hence the required
total time, including the join, is at most
\begin{equation}
 2\Delta+4\bigl(\theta+s_0/J_*+2H/Q+c_{\mathrm{loss}}g+E_N+2\rho\bigr)
       <0.1651<\gamma .                              \label{eq:medium}
\end{equation}

\paragraph{Narrow jobs.}
Let $\mathcal R$ be the integral of the flexible capacity left after charging the sampled
widths and columns. Since $u_i\ge0$, test~\eqref{eq:area} gives
$\area(S_N)\le\mathcal R+H(\beta+1/K_f)+QB_0\mu$.
While jobs remain, in an interval of width $a>w_0$ and length $l$ the shelf bound gives
packed area at least $(a-w_0)(l-\delta_N)$ in the padded dimensions. The loss is at most
$w_0 l+\delta_N$, also valid for skipped intervals of width at most $w_0$. There are at
most $F$ intervals. Allowing for the padding and adding the narrow band jobs, the area
still to pack, apart from pool leftovers, is at most
\[
 H(w_0+\beta+1/K_f)+X+(\chi_C+\chi_G)Z+E_N+2\rho .
\]

Use time as the base in $I$. Pack the pool leftovers separately by NFDH. Their durations
fit the base $h$ and their area is at most $\Theta_P$. For the other narrow jobs the
duration is at most $\Delta$, so use the stronger shelf bound with denominator
$h-\Delta$. Both packings have maximum height $w_0$. Using $2(\chi_C+\chi_G)<\alpha$ and
allowing for rounding in both packings, the total width is at most
\begin{equation}
 2w_0+4(\Theta_P+2\rho)+
 \frac{H(w_0+\beta+1/K_f)+s_0/J_*+(\chi_C+\chi_G)g+E_N+4\rho}
      {1/2-2^{-15}} <0.236<r .                       \label{eq:narrow}
\end{equation}
Append the discarded tiny jobs serially after $H$. This proves
Proposition~\ref{prop:dual}. Appendix~\ref{app:checks} verifies both numerical bounds.

\subsection{The outer search and processor assignment}
In original units $T_0\le\OPT\le3T_0$. For the upper bound, schedule all jobs of width
above $1/2$ serially and list-schedule the others afterwards. The first phase takes at
most twice its area. In the second, start the head of a fixed list whenever it fits.
Until the last start the utilised width is greater than $1/2$ between events. The second
phase thus takes at most twice its area plus $\max_jp_j$.

The initial upper endpoint accepts by Proposition~\ref{prop:dual}. A rejected test keeps
the lower endpoint at most $\OPT$, and an accepted one supplies the required upper
certificate. This argument allows acceptance even at $T<\OPT$. After $O(\log(2M))$
bisection steps the upper endpoint is at most $\OPT+T_0/M\le(1+1/M)\OPT$. Therefore the
returned schedule satisfies
\[
       (3/2+10/M)(1+1/M)\OPT\le(3/2+12/M)\OPT
                   \le(3/2+\ee)\OPT .
\]
This is the dual-approximation method of Hochbaum and Shmoys \cite{hs}.

\paragraph{Fixed processor labels.}
The capacity criterion for rigid tasks follows by assigning free labels at each
start~\cite{jt,spaa}. To avoid sorting all $2n$ events, first assign labels to the
following reserved intervals.
\begin{itemize}
\item Combine huge jobs with identical rounded intervals. Keep each explicit long object,
  serial band job, intermediate job and packet as one interval.
\item Use one interval for each medium column and one for the residual shelves of each
  positive configuration time. Include $I$ and the at most two components of $J$.
\end{itemize}
Use the actual integer demand needed within each interval. For simultaneous jobs take the
sum, for successive jobs the maximum. Thus a horizontal shelf uses the sum of its
demands, and consecutive shelves reuse the maximum of these sums. In $I$ take the sum of
the maximum demands on the time-base shelves. Each resulting demand is at most $m$ times
the width charged. In particular, a serial interval spanning several slots fits the width
charged in every slot. The interval demands therefore sum to at most $m$ at every time,
including for odd $m$.

Omit empty reservations and sort the remaining interval events with releases before
starts. The free sequence initially consists of labels $1,\ldots,m$. Give each starting
interval a prefix of the required size, remove the prefix, and concatenate it back at
completion. Active sequences and the free sequence always partition the labels. Within a
sequence give simultaneous children consecutive disjoint slices and reuse prefixes for
successive children. The appended jobs may use prefixes of the full label set. Shortening
a rounded job never changes its labels.

There are only $O(M^2)$ nonempty reserved intervals, by the duration cutoffs
and~\eqref{eq:support}. Store the initial sequence as a range and each subsequent slice
or concatenation as a record pointing to earlier records. A scan of the contents
determines all slice lengths. This takes $O(n)+M^{O(1)}$ operations and $O(n)$ records,
since each nonempty interval contains a job and the nesting depth within it is bounded.
An individual label can be recovered by tracing a rank through these records.

If explicit label runs are needed, sweep the individual job events in $O(n\log(2n))$
time. Maintain a queue of disjoint consecutive-label runs. On a start detach whole runs
and split at most one last run, retaining the chain until completion. On release append
the chain in constant time. Reporting $z$ runs over all jobs costs $O(n+z)$ after
sorting.

\section{Running time}\label{sec:time}
Set $\Delta_{\min}=2^{-(15+J_*-1)}=2^{-1550}$. Then $1/s_*=O(M)$, $1/\sigma=O(M^2)$ and
$1/\mu=O(M^3)$ with absolute multipliers. Define
\[
 U_L=\left\lceil\frac{C_1+R_S y_*}{\Delta_{\min}}\right\rceil,\qquad
 B_{\max}=\left\lceil\frac{3A+2R_S y_*}{\Delta_{\min}}\right\rceil .
\]
There are at most $U_L$ explicit long objects and serial band jobs, each with $O(M)$ grid
starts since its duration scale is bounded below by an absolute constant. Each of at most
$B_{\max}$ crossing guesses has $O(M^2)$ possible identities by the area bound and
$O(M^3)$ possible starts. At most $2QB_{\max}$ block boundaries each have $O(M^3)$
positions.

\paragraph{Size of the table.}
There are at most $2QB_{\max}$ exact time counters. Each has $O(M^3)$ values. Index each
distinct configuration demand by its rank. Each slot has at most $N_C+1$ labels, counting
the unwritten value. Thus the number of states per stage is bounded by
\[
 (1+\lfloor H/\mu\rfloor)^{2QB_{\max}}
 (N_C+1)^{QK_f B_{\max}} .
\]
The second factor is an absolute constant. The table stores the least cost at each state,
so the cost contributes no further dimension. There are $O(M^2)$ stages and at most
$2QB_{\max}$ transitions per state. One can scan all $O(M)$ huge start events when
checking a transition. The service LP has constant dimensions. Enumerate column bases,
solve and check each system, and take a feasible basis of minimum cost~\cite{schrijver}.
This takes a constant number of arithmetic operations.

\paragraph{An explicit degree.}
The exponent contributions are $U_L$ for placements, $5B_{\max}$ for crossings,
$6QB_{\max}$ for boundaries and $6QB_{\max}$ for states. A conservative degree before
searches in input lists is therefore
\[
 d_0=U_L+(5+12Q)B_{\max}+12 .
\]
The last term covers the $O(M^2)$ reserve choices, table stages, event scans,
construction of profiles and bisection. For example, even rebuilding a profile by
comparing all pairs of its $O(M)$ events takes only $O(M^2)$ operations once its
aggregate widths are known. The dominant contribution to this degree is the factor
$1/\Delta_{\min}$.
Indeed $C_1+R_S y_*<2^{31}$ and $3A+2R_S y_*<2^{32}$, since
$y_*=1/384$. Hence $U_L\le2^{1581}$ and $B_{\max}\le2^{1582}$.
Using $5+12Q<7\cdot2^{12}$ gives
\[
 d_0+100\le 2^{1581}+7\cdot2^{1594}+112<2^{1597}=d.
\]
This leaves room for the list searches and bit operations below.

\subsection{Preparing the input without a full sort}\label{sec:input}
\paragraph{Duration classes.}
Every possible trial horizon belongs to
$\{T_0(1+j/M):0\le j\le 2M\}$.
Put $\sigma_{\min}=\Delta_{\min}/(A_0M^2)$. For all these horizons take the union, in
original time units, of all band and class cutoffs and all rounding breakpoints $Tiq/M$
for dyadic scales $q$ from $1$ down to $\sigma_{\min}$ and $M/2\le i\le M$. There are
$O(M^2\log(2M))$ breakpoints. Sort them and locate each input duration once by binary
search, distinguishing equality. In each actual trial a merge with its own breakpoints
labels the resulting ranges. Scan jobs in input order, appending them to the appropriate
rounded-duration lists. This gives the prescribed tie order and the ordinary pools in
$O(n)$ operations plus a polynomial in $M$ per trial.

For small-width huge jobs store cumulative widths and the ranges of equal rounded
duration. The cuts $\tau,\xi$ delimit contiguous sublists. Find all width-band boundaries
and budget prefixes by binary search on the cumulative widths. Intersect the resulting
constant number of ranges with the rounded-duration ranges to recover the exact profile
by prefix differences. The jobs wider than $\kappa$ are available separately in a list of
constant size. No branch has to scan the bulk lists.

\paragraph{Weighted cuts.}
Given $l$ positively weighted items, a cut at a prescribed cumulative weight in key order
takes $O(l)$ operations. Break ties by input index. Select the median key, sum the
weights on each side and continue in at most half the list. For completeness, the
linear-time selection algorithm~\cite{bfprt} groups the keys in fives
and recursively selects the median of the group medians. At least
$3l/10-O(1)$ keys lie on each side of this pivot, since half of the full
groups contribute at least three keys each to the corresponding side.
After partitioning, recurse on the side containing the required rank.
The two recursive sizes sum to at most $9l/10+O(1)$, giving linear cost
by induction. The successive weight tests thus have total cost $O(l)$. A cut at a
junction separates the two groups without deleting a job. For $r$ sorted cuts, locate the
middle cut first and recurse on disjoint lists, isolating any crossed job and resolving
all cuts in its weight interval at once. The cost is $O(l\log(2+r))$ plus $O(r\log(2+r))$
for managing the requests. Applied to the short medium jobs with width as key and
duration as weight, this costs $O(n)$ per trial since $K_s$ is constant.

\paragraph{All packet cuts at once.}
In original units, the serial jobs of duration at most $T_0\sigma_{\min}$ are tiny in
every trial. Call them the core. The other serial jobs number at most
$2/\sigma_{\min}=O(M^2)$, since the total serial duration is at most $2T_0$. Sort these
other jobs by decreasing width, breaking ties by input index. By binary search distribute
the core among the gaps of this order and sum the original durations in each gap.

For every possible horizon and band, scan the gap totals interleaved with the other
serial jobs that are tiny for that choice. Mark all packet cuts at multiples of $Ts_*$,
recording each cut internal to a gap as a cumulative duration relative to that gap. There
are $O(M^2)$ requests in all, since there are $O(M)$ horizons, a constant number of bands
and $O(M)$ packets per choice. Apply weighted cuts once in each gap with the same width
order. Each crossed job is isolated and no requested cut splits any remaining group, so
internal order is immaterial. Thus one scan per actual trial recovers the exact packet
maxima, crossed jobs and lists of whole jobs. Store prefix sums of the durations of
surviving whole jobs. Changing $D$ only deletes a prefix of the packet array, so the
discarded duration is available in constant time.

\paragraph{Shelf order.}
In the final expansion round shelf heights upwards on a geometric grid of ratio $1+\rho$,
where $\rho=2^{-18}$. Start at the corresponding height bound ($\delta_N$, $\Delta$ or
$w_0$) and stop at the first level at most $\rho/n$, using this level also for smaller
heights. Keep bases unchanged. For every subset of original area $A'$, its padded area is
at most $(1+\rho)A'+\rho\le A'+2\rho$, since every base is at most one. Binary search
among the $O(\log(2n))$ levels and concatenation of the buckets give the required order
in $O(n\log\log(4n))$ operations.

If the binary lengths of the input integers are available as record fields, this last
cost drops to $O(n)$. The difference of the lengths of numerator and denominator
estimates a base-two logarithm to within one. For normalised durations obtain the scale
of $T$ by doubling from $p_{\max}$, using $T\le3np_{\max}$. Thus the dyadic range of each
height is known to within a constant number of indices. Clamp indices to the grid range
and tabulate the geometric levels meeting each dyadic range in one merge. Each range
meets only a constant number of levels, so exact comparisons identify the bucket in
constant time.

\paragraph{Total cost.}
The one-time searches and weighted cuts take $O(n\log(2M))$ operations plus a polynomial
in $M$. The $O(\log(2M))$ actual trial scans have the same total bound. For $a\ge1$,
$a\log(2n)=O(n+a\log(2a))$ by $\log x=O(x)$ for $x\ge1$. Thus the prefix searches in all
branches cost $O(n)+O(M^{d_0+1})$ when $a=O(M^{d_0})$. The preliminary tables and scans
over possible horizons cost $O(M^6)$ beyond the input term. Including the single output
expansion gives
\[
 O\bigl(n(\log(2k)+\log\log(4n))\bigr)+O(k^d),
\]
or $O(n\log(2k))+O(k^d)$ with the length fields.

\section{Conclusion and open questions}
The algorithm uses its extra half horizon to restore the jobs omitted when simplifying a
feasible schedule. The remaining assignment has a constant number of time coordinates,
and each coordinate takes polynomially many values in $k$. This gives polynomial
dependence on $1/\ee$ for the absolute ratio $3/2+\ee$, even when the binary processor
count is large.

\begin{enumerate}
\item Can a polynomial-time algorithm attain exactly $3/2$ for arbitrary binary processor demands?
\item For a moldable job, the algorithm may choose among explicitly listed pairs of
  processing times and processor demands. Can the same polynomial dependence on $1/\ee$
  be obtained when neither processing time nor processor work is monotone in the chosen
  demand? In the rigid proof the width of each long job is already known when its
  completion time is chosen.
\item Can one represent the available processor capacity with fewer time coordinates
  while still reconstructing a nonpreemptive schedule? This would address the large
  polynomial degree in the present implementation.
\end{enumerate}

\appendix
\section{Checking the parameters}\label{app:checks}
The bounds are largest at $M_0=32$ and $\Delta_0=2^{-15}$ when these replace $M$ and
$\Delta$ in error terms. In denominators involving the reserve length use $h\ge1/2$.

\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Symbols & Values & Use\\\midrule
$w_0,\theta,\beta$ & $2^{-12},2^{-16},2^{-14}$ & Width, grouping and variation\\
$r,\gamma$ & $127/512,5461/32768$ & Width of $I$ and total length of $J$\\
$R_S,R_N,J_*$ & $2^{39},2^{20},1536$ & Band ratios and level count\\
$K_H,\kappa$ & $4096,2^{-27}$ & Huge-job bands and budget step\\
$K,\eta,c$ & $128,2^{-6},2^{-18}$ & Long-job pools\\
$Q,K_f$ & $2048,2048$ & Block pairs and slots per flexible block\\
$\rho$ & $2^{-18}$ & Relative shelf rounding step\\
\bottomrule\end{tabular}
\end{center}

\paragraph{Placement and grouping.}
The completion times $\tau,\xi,B,E$ of huge jobs are multiples of $1/M$. The time
condition $3\gamma+2/M\le h$ reduces to $3\gamma\le1/2$. For the widths and grouping
errors we have
\begin{align*}
 2/K_H+12K_H\kappa&<1/1024, &r+1/1024&<1/4,\\
 \max\{\beta,\eta c\}&<w_0, & 2H+h&\le4,\\
 \Theta_P&=2497/65536<0.03811, &K_s\Delta_0/(R_SR_N)&\le\theta .
\end{align*}

\paragraph{Counts and service.}
Using $s_0=59$, $\alpha=59/4$, $y_*=1/384$, $g=3A/R_S$ and $A=34619412$ gives
\[
 2+2Q(3A+2R_S y_*)\le A_0=2^{59},\qquad
 2(2+\chi_G+\chi_C)<2\cdot6.001<\alpha .
\]
To check the reserve sizes, use the following upper bounds in the two
expressions on the left of the strict inequalities in
\eqref{eq:medium} and~\eqref{eq:narrow}.
\[
 H\le55/32,\qquad \chi_G\le2^{-24},\qquad E_N\le2^{-46},\qquad
 g=\frac{103858236}{2^{39}}<\frac{189}{10^6}.
\]
With $\Delta\le2^{-15}$ and $\Theta_P=2497/65536$, direct substitution
bounds the required time in $J$ by $0.16505<\gamma-0.001$ and the
required width in $I$ by $0.23403<r-0.012$. Both include the padding of
shelf heights.

Finally, subtract $3/2$ from the approximation factors and multiply by $M$. For
arithmetic and bit implementations the results are $11.5+10/M$ and $13+21.5/M+10/M^2$,
respectively. Both decrease with $M$ and are at most $12$ and $14$, respectively, at
$M_0$.

\section{Bit implementation with compact output}\label{sec:bit}

The bit implementation uses full sorting, exact shelf heights and an event sweep over
individual jobs. This avoids geometric padding and keeps the arithmetic on start times
short. We charge for the bits of operands and addresses on a random-access machine. A
logarithmic addressing cost is sufficient for all the bounds below. The output consists
of a common dyadic time unit, rational multiples of that unit for the starts, and the
prefix, suffix and concatenation records for processor labels. This avoids printing the
same long numerical scale or processor count for every job.

\subsection{Encoding the general input on a fine time grid}
For each positive input time, its binary numerator and denominator determine
$e_j=\lfloor\log_2 p_j\rfloor$ by their bit lengths and one shifted comparison. Let
$D=2^{\max_j e_j}$, choose $b=\lceil\log_2(nM)\rceil$, and put $G=D2^{-b}$. Replace $p_j$
by the integer $u_j=\lceil p_j/G\rceil$ in time units of length $G$. Thus
\[
   1\le u_j\le4nM+1,\qquad
   nG\le D/M\le\OPT/M .
\]
If an original schedule orders its jobs by start time, delay the job of zero-based rank
$i$ by $iG$ and run it for $G u_j$. Two jobs sharing a processor in the original schedule
keep their time order and disjointness, since their delays differ by at least $G$. The
fixed processor sets therefore still work. In particular the optimum $\OPT_U$ in integer
units satisfies
\[
           G\OPT_U\le (1+1/M)\OPT.
\]
Computing $u_j$ needs only a quotient bounded by $4nM+1$. If $e_j<\log_2 G$, set $u_j=1$.
Otherwise shift one operand by the dyadic exponent and binary-search the bounded
quotient. Both shifted operands have length $O(L_j+\log(2nM))$, where $L_j$ is the input
length of job $j$, because their ratio is between $1$ and $4nM+1$. Schoolbook
multiplication by the trial quotient uses $O((L_j+\log(2nM))\log(2nM))$ bit operations
per comparison. This also covers very different orders of magnitude among the original
durations.

In these units initialise the bisection with endpoints $U$ and $5U$, where
\[
         U=\max\left\{\max_j u_j,\ \left\lfloor\frac{\sum_j u_jd_j}{m}\right\rfloor\right\}.
\]
We have $U\le\OPT_U$ and $U\ge1$. The normalised work in integer time units is less than
$U+1\le2U$, giving $\OPT_U\le5U$ by the same list argument as before. Bisect to interval
length at most $U/M$. Every tested $T$ now has numerator and denominator of
$O(\log(2nM))$ bits since $U=O(n^2M)$. The compact label assignment can use completion
events of the padded jobs. Restoring each job's original shorter duration preserves its
assigned processors. The final ratio is at most

\[
       (3/2+10/M)(1+1/M)^2\le 3/2+14/M\le3/2+\ee
\]
for $M\ge32$. Thus the precision reduction is charged explicitly.

\subsection{Arithmetic in a trial}
Write $T=a/b$ in integer time units. Use $mD_w$ as common width denominator, where $D_w$
is a fixed power of two covering all copy and reserve widths and the budget step. Such a
constant exists because $\Delta\ge2^{-1550}$. Compute integer shelf capacities by
dividing the common numerator by $D_w$ and rounding down. All aggregate width numerators,
including sums over the job list, have $O(\log(2mnM))$ bits.

Before solving the LP use $aK_f/\mu$ as common time denominator. It covers the normalised
times $u_j/T$, grid points, slot lengths and all service requirements. Since
$1/\mu\le2^{1609}M^3$, these time numerators and denominators use $O(\log(2nM))$ bits.
Each table counter has at most $1610+3\log_2 M$ bits, and both the number of counters and
the number of slot labels are bounded by absolute constants.

The matrix of~\eqref{eq:length}--\eqref{eq:service} has constant dimensions and integer
entries at most $q_0$. By Cramer's rule, each basis solution needs only the common time
denominator multiplied by the absolute basis determinant, bounded by a constant by
Hadamard's inequality. After clearing denominators, every determinant product contains at
most one right-hand side entry. Thus basis coordinates, feasibility tests and restored
starts still use $O(\log(2nM))$ bits for times. Multiplying by $T$ returns to units of
$G$.

Widths enter slot labels, path costs, the area test and the LP objective. The basis
matrix and its right-hand side are independent of their numerical precision. Compare
objectives with their common width denominator cancelled. The threshold $\Lambda$ has
$O(\log(2M))$ bits by~\eqref{eq:loss}. Consequently each product for a cost or area
comparison uses at most one long operand and a multiplier of $O(\log(2nM))$ bits. Every
intermediate integer has $O(N+\log(2k))=O(N)$ bits, since the binary encoding of $\ee$
bounds $\log_2 k$.

\subsection{Accounting for demands of different bit lengths}
We give the details for unequal binary demand lengths, since writing or comparing a
number of $\log m$ bits for each of many small jobs would give a larger bound. Store bit
lengths along with the input integers. Merge sorting demands compares lengths first. If
the lengths agree, the bit comparison can be charged to the item removed at that merge
step. Each item is removed at most once per merge level. Sorting demands consequently
costs $(L+n\log^{O(1)}(2n))\log^{O(1)}N$ bit operations. Sorting the integer durations
costs $n\log^{O(1)}(2nM)$.

For summation over job lists, form a balanced binary tree of interval sums. At any one
level, the nodes cover disjoint sets of entries. The sum of the bit lengths of their sums
is at most the sum of the leaf bit lengths plus $O(n\log(2n))$, by bounding each sum by
its largest term times $n$. The same reasoning applies to the leaves $u_jd_j$ used for
total work. The quotient in the definition of $U$ is polynomial in $n,M$ and can be found
by binary search with small trial multipliers. A fixed number of scans or trees per
parameter type costs $M^{O(1)}N\log^{O(1)}N$. To find the boundaries of the equal-width
grouping bands or the chosen huge prefixes, locate each cumulative weight by walking its
tree in $O(\log(2n))$ operations. There are only $M^{O(1)}$ such searches in a branch.
For the band scores, compute $X_i$ by summing $u_jd_j$ over the appropriate nonserial
jobs before division by the common $mT$. The serial term uses the count $t_i$. Each of
the $J_*$ tests incurs at most a fixed multiple of the cost of one scan and one sum tree.
Once the index boundaries are known, lists are traversed by index. Comparisons of a
demand with a fixed input-class cutoff can use its integer floor and compare bit lengths
first. Computing these floors multiplies or divides by constants or $M^{O(1)}$-bounded
integers. Packets use the cumulative time in the tiny list sorted by width. With these
conventions all preparation, all explicit placements, all tables and all LPs satisfy the
bit bound in Theorem~\ref{thm:main}.

\paragraph{Filling shelves by prefix queries.}
Use the same sum tree on the list of demands in shelf order. For a shelf of integer
capacity $C$, find the longest fitting prefix of the unplaced suffix. Decompose the
suffix into $O(\log(2n))$ subtrees in order, subtracting a subtree sum when it fits.
Descend into the first subtree that fails to locate the first refused job. A sum longer
in bits than the remaining capacity can be rejected by length. Hence a shelf costs
$O(\log(2n)\log(2+C))$ bit operations apart from addressing and writing its jobs.

For a shelf closed by width, the demands accepted plus the first refused demand exceed
$C$. Thus $\log(2+C)$ is at most the maximum bit length among those demands plus
$O(\log(2n))$. Within an interval the refused job starts the next shelf if one opens.
Each demand pays at most twice, apart from the last shelf and refusal per interval, which
can be charged $O(\log(2m))$ bits each. The number of such intervals is bounded by an
absolute constant by~\eqref{eq:support}. This also covers the half-width reserve and the
bounded number of ordinary copies. In $I$ the base of each shelf is time. Start all these
shelves at the left
endpoint of $I$ and record only the short time coefficients of successive
jobs. The final sweep assigns the labels, so we need no cumulative processor
offset for each job.

\paragraph{Compact output and total cost.}
Sweep the starts and completions of all padded jobs using the short time coefficients.
Begin with the single range $1,\ldots,m$. At a start record the prefix and remaining
suffix of the free sequence, referring to the input demand for the cut position. At
completion concatenate the released prefix to the free sequence. The partition invariant
of Section~\ref{sec:correct} guarantees each cut exists. We need no explicit lengths of
the free sequences. The $3n+1$ records take $O(n\log(2n))$ bits in addition to the time
coefficients and the shared scale.

Put $b'=\lceil\log_2(2nM)\rceil$. Converting the input takes $O((L+nb')(b')^2)$
elementary bit operations before addressing costs. Each sum-tree level costs $O(L+nb')$
for additions, and a search visits $O(\log(2n))$ nodes with at most $O((N+b')(b')^2)$
work per node. The same per-node bound suffices for an aggregate comparison, a DP cost
update or a basis objective comparison. All tables have addresses of
$O(\log(2N)+\log(2M))$ bits by the state count in Section~\ref{sec:time}. The full sorts,
list scans and final sweep cost $N\log^{O(1)}(2nM)\log^{O(1)}(2N)$ per pass. The
enumeration, stages and profile scans are covered by $M^{d_0}$ as before. Absorbing fixed
powers of $\log(2M)$ into one more power of $M$ gives $O(k^d N\log^{O(1)}(2N))$, proving
Theorem~\ref{thm:main}.

\section{The cost of choosing a duration cutoff}\label{app:spaa}

Why do we charge nonserial area and the number of serial jobs separately
in \cref{lem:overlap}? A seemingly stronger requirement is that the
fraction of work in an intermediate band be at most the cutoff itself.
We examine this requirement for the enumeration in
Jansen~\cite[Sections~2.1 and~2.5]{spaa}. The comparison is independent of
the proof of \cref{thm:main}.

\subsection{How small the cutoff can be}

Following steps (1)--(3) of~\cite[Section~2.5]{spaa}, first divide the
durations by the length of a list schedule in nonincreasing order of demand.
Write $p_j$ for these scaled durations and $d_j$ for the integer demands.
With $W=\sum_j p_jd_j$, the condition in~\cite[Section~2.1]{spaa} is
\begin{equation}\label{eq:old-band}
 0<\delta\le\ee/15,\qquad 1/\delta\in 2\mathbb Z,\qquad
 W(\delta):=\sum_{\delta^5<p_j\le\delta}p_jd_j\le\delta W.
\end{equation}
The enumeration tests $T_i=1/2+i\delta$ for $0\le i\le1/(2\delta)$.
The largest admissible cutoff gives the shortest such enumeration.

\begin{proposition}\label{prop:cutoff}
Let $\ee=1/k$ with $k\ge1$ integral and put $a=14k$. For every integer
$r\ge1$ there is an instance with $r+1$ jobs and integer input data
for which the largest cutoff satisfying~\eqref{eq:old-band} is
$(a^{5^r}+2)^{-1}$. Enumerating all horizons requires at least
$a^{5^r}/2+2$ iterations.
\end{proposition}
\begin{proof}
Set $u_i=a^{-5^i}$ for $0\le i\le r$. Take one job of duration one
and demand one. For each $1\le i\le r$ take a job of duration $u_i$
and demand $2u_{i-1}/u_i=2a^{4\cdot5^{i-1}}$. Choose $m$ at least the
sum of all demands. All jobs can start together, so the list makespan
is one. Multiplying all durations by $D=a^{5^r}$ gives integer input
times and restores these same $u_i$ upon scaling.

We have $W=1+2\sum_{i=0}^{r-1}u_i<2$, since the sum is at most
$1/(a-1)$. For $u_r\le\delta\le1/(15k)<u_0$ there is an $i$ with
$u_i\le\delta<u_{i-1}$. Then $\delta^5<u_i$, so job $i$ alone contributes
$2u_{i-1}>\delta W$ to the band. Below $u_r$ the band is empty.
Since $D$ is even, the largest permitted cutoff is $1/(D+2)$. The
enumeration now has $1+(D+2)/2$ horizons.
\end{proof}

For the largest cutoff in the proof, choose $m=120(D+2)^8$. This covers
the sum of the demands and lies strictly above the threshold $96/\delta^8$
for the large-processor case of~\cite[Section~2.5]{spaa}.
For fixed $k$ the number of horizons in this family grows doubly exponentially with $n$.
In particular, enumerating every horizon with this rule cannot have cost
$O(n\log(2n))+f(k)$. With $r=k$ the same example has just $k+1$ jobs
and $2^{2^{\Omega(k)}}$ horizons. Its binary length is $O((k+1)\log D)$.

An empty band gives an upper bound of the same order in $n$ at fixed
accuracy. Put $a_+=2\lceil15/(2\ee)\rceil$. For the $n+1$ choices
$\delta_i=a_+^{-5^i}$, $0\le i\le n$, the bands
$(\delta_i^5,\delta_i]$ are pairwise disjoint. At least one of them
is empty, so there is always a permissible reciprocal at most $a_+^{5^n}$.

\subsection{Counting guesses at a fixed cutoff}

Write $x=1/\delta$. In the large-processor case the enumeration uses
$\alpha=1/(48x^8)$ and grid spacing $1/x^2$~\cite[Sections~2.2
and~2.5]{spaa}. There are $S=x^2+4x$ start indices. After scaling by
$T_i\ge1/2$, the total work is at most $2m$. Each individually placed
large job has duration greater than $1/x$ and demand greater than
$\lfloor\alpha m\rfloor$, hence greater than $\alpha m$. There are
fewer than $96x^9$ such jobs. For large jobs of smaller demand, each
entry of the load vector is indexed by a start and a rounded duration.
The durations run from $1/x+1/x^2$ to $1/2+1/x$ in steps of $1/x^2$.
There are therefore $x^2/2$ duration indices and $1+2/\alpha$ possible
values per entry. Thus the product of the two numbers of guesses is at most
\[
 S^{96x^9}(1+96x^8)^{Sx^2/2}=2^{O(x^9\log(2x))}.
\]
This counts start assignments and load vectors before feasibility tests.
We give two examples to distinguish raw vectors from feasible assignments.

\paragraph{Independent coordinates.}
Take $r=k$ in \cref{prop:cutoff} and add a single job of demand one and
scaled duration $1/4$. We still have $W<2$ and the largest cutoff is
unchanged. At $T_i=1$ the new job is large and narrow and has
$\Omega(x^2)$ possible starts, where $x=D+2$. Even allowing just two
values for each corresponding load coordinate gives $2^{\Omega(x^2)}$
raw vectors, triply exponential in $k$. Enforcing the multiplicity of
this one job before generating the vectors eliminates almost all of them.

\paragraph{Capacity-feasible assignments.}
Instead add $t=\lfloor D/100\rfloor$ identical jobs of scaled duration
$4/D$ and demand three to the original $k+1$ jobs. The additional work
is at most $12/100$. Again $W<2$, all jobs start together in the list
schedule, and the same cutoff is maximal. Use $m=120(D+2)^8$, $x=D+2$
and $T_i=1$. The new jobs are large and have demand greater than
$\lfloor\alpha m\rfloor=2$. Choose any $t$ distinct starts among the
first $\lfloor x^2/2\rfloor$ grid points. The rounded additional jobs finish by time one,
and even the sum of all demands is below $m$. Counting the
added jobs as indistinguishable still gives at least
\[
 \binom{\lfloor x^2/2\rfloor}{t}
 \ge \left(\frac{\lfloor x^2/2\rfloor}{t}\right)^t
 =2^{\Omega(D\log D)}=2^{2^{2^{\Omega(k)}}}
\]
feasible choices for these starts. Here $n=k+1+t$ and the input length
is $O(n\log D)$. This example uses a large number of jobs.

These counts concern exhaustive enumeration with the stated rule. They
leave open the cost of implementations that prune the search, stop early
or change the cutoff condition. In our construction the reserves pay
for an absolute error. The averaging in \cref{lem:overlap} consequently
bounds the reciprocal of the selected cutoff by an absolute constant.

\section*{Declaration of Generative AI Use}

The authors used GPT Astra to help develop the proof of the main theorem.
OpenAI's Codex assisted in reviewing the published literature,
comparing the algorithms and their running times,
checking proof arguments, running computational checks on the parameter
bounds and the dynamic program, and drafting and revising the text and
\LaTeX{} source.

\clearpage

\end{document}